\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\DisableLigatures{encoding=T1,family=lmtt}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{alltt}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[labelfont=bf,font=small]{caption}
\usepackage{subcaption}
\usepackage{hyperref}

\definecolor{linknavy}{HTML}{1B365D}
\definecolor{accentcobalt}{HTML}{234E70}
\definecolor{accentbrick}{HTML}{9E3B2B}
\definecolor{mutedslate}{HTML}{4A5568}
\definecolor{softfill}{HTML}{F7F9FC}
\definecolor{bodyfill}{HTML}{DCE6F0}
\definecolor{capfill}{HTML}{F2D6CF}

\hypersetup{
  colorlinks=true,
  linkcolor=linknavy,
  citecolor=linknavy,
  urlcolor=linknavy,
  pdftitle={A Subdivision-Free 7/5 Bound for Kuperberg's Enclosing Quadrilateral Problem},
  pdfauthor={Chris Heddon}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\turn}{turn}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Kt}{\tilde{K}}
\newcommand{\Qs}{Q_{\mathrm{side}}}
\newcommand{\Tmid}{T_{\mathrm{mid}}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\tcode}[1]{\texttt{#1}}

\setlist[enumerate,1]{leftmargin=2em,itemsep=3pt,topsep=4pt}
\setlist[itemize,1]{leftmargin=1.8em,itemsep=3pt,topsep=4pt}

\title{\Large\bfseries A Subdivision-Free $7/5$ Bound for Kuperberg's\\[4pt]
Enclosing Quadrilateral Problem}
\author{Chris Heddon}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove that every convex body $K$ in the plane is contained in the convex hull of at most four points, with area at most $\tfrac75\,|K|$. The factor $7/5=1.40$ improves the classical bound $\sqrt2\approx1.41421$ of Chakerian and Lange, the explicit bound $(1-2.6\cdot10^{-7})\sqrt2$ of Fodor and Grundbacher, and the bound $141/100$ obtained by Tanaka in a Lean formalization registered on 5~December 2026. Kuperberg's conjectured optimal constant $3/\sqrt5\approx1.34164$ is not reached. The proof is elementary apart from one exact integer computation. After an affine normalization by a maximal-determinant frame we test, in order, the unit square, two axial trapezoids and a quadrilateral bounded by translated frame sides, whose area is at most twice the square of the normalized area by an exact identity. If all four candidates fail, the convex hull of the body and the four side midpoints of the square has area below $143/200$. For every such hull, one of six middle-chord trapezoids has area below $97999/100000$. If all six tests failed, each of $621$ quadratic expressions in $40$ coordinates would be nonnegative. Yet their positively weighted sum is bounded above on the entire unit cube by $-6233119534680082430560$. This single integer calculation requires no subdivision. The entire argument, from Lebesgue measure on $\mathrm{EuclideanSpace}\ \R\ (\mathrm{Fin}\ 2)$ to the integer replay, is formalized in $5{,}445$ lines of Lean~4.37.1. The coefficient check runs inside the kernel via \code{decide +kernel}. The proof library contains no \code{sorry} and no \code{native\_decide}, and it depends only on the standard axioms. Its main theorem matches the Formal Conjectures statement for \texttt{arXiv:2610.08168} by \code{Iff.rfl}, with $7/5$ in place of $3/\sqrt5$. Lean's kernel, its hardened paranoid build and four independently implemented kernels accept the exported proof.
\end{abstract}

\section{Introduction}
\label{sec:intro}

For a convex body $K\subset\R^2$ (a compact convex set with nonempty interior) let $q(K)$ denote the infimum of the areas of convex quadrilaterals containing $K$, where degenerate quadrilaterals, in particular triangles, are allowed. The ratio $q(K)/|K|$ is invariant under invertible affine maps, and the problem is to determine
\[
  c_4=\sup_K\frac{q(K)}{|K|}.
\]
Chakerian and Lange~\cite{ChakerianLange1971} proved $c_4\le\sqrt2\approx1.41421$. In 1983 Kuperberg~\cite{Kuperberg1983} proved strict inequality without an explicit improvement and proposed the following conjecture (see also~\cite[Conjecture~1.1]{Vigh2026}).

\begin{quote}
\textbf{Kuperberg's conjecture.} Every convex body $K$ in the plane satisfies $q(K)\le\frac{3}{\sqrt5}\,|K|$, with equality only for affine-regular pentagons.
\end{quote}

The value $3/\sqrt5\approx1.34164$ is attained by the regular pentagon, so $c_4\ge3/\sqrt5$, and for pentagons the conjecture is a theorem of Hong, Ismailescu, Kwak and Park~\cite{Hong2023}. The first explicit improvement of $\sqrt2$ was obtained by Fodor and Grundbacher~\cite{FodorGrundbacher2026}, who proved $c_4\le(1-2.6\cdot10^{-7})\sqrt2$ using stability estimates in Ismailescu's proof of the $\sqrt2$ bound. In October~2026 V\'igh~\cite{Vigh2026} proposed the stronger \emph{chord conjecture} for convex polygons, which requires each enclosing side to be parallel to a side or diagonal of the given polygon, and showed that it implies the inequality of Kuperberg's conjecture. The inequality parts of both conjectures were then stated in Lean in the Formal Conjectures repository~\cite{FormalConjectures2026}, in the file \code{FormalConjectures/Arxiv/2610.08168/KuperbergQuadrilateral.lean}. On 5~December 2026 Tanaka~\cite{Tanaka2026} registered a Lean formalization of the bound $c_4\le141/100=1.41$ with the Palomar registry, as entry \code{PALOMAR-2026-12-05-000045}. Its final step is a kernel-checked branch-and-bound certificate over a five-dimensional parameter domain, with $1{,}188$ leaves across $26$ subtrees.

Our main result is the following.

\begin{theorem}[Seven-fifths enclosure]
\label{thm:main}
Let $K\subset\R^2$ be compact and convex with nonempty interior. Then there are points $q_1,q_2,q_3,q_4\in\R^2$, not necessarily distinct, such that
\[
  K\subseteq\conv\{q_1,q_2,q_3,q_4\}
  \quad\text{and}\quad
  \bigl|\conv\{q_1,q_2,q_3,q_4\}\bigr|\le\tfrac75\,|K|.
\]
Consequently $c_4\le 7/5$.
\end{theorem}

\begin{corollary}
\label{cor:compare}
$\tfrac75<\tfrac{141}{100}$ and $\tfrac75<(1-26\cdot10^{-8})\sqrt2$. In particular the distance $\sqrt2-\tfrac75\approx0.014214$ below the classical constant is more than $3.37$ times the distance $\sqrt2-\tfrac{141}{100}\approx0.004214$.
\end{corollary}

\paragraph{Scope.} Theorem~\ref{thm:main} is an inequality with the explicit constant $7/5$. It does not prove Kuperberg's conjecture, which would require the constant $3/\sqrt5$, and it makes no claim that $7/5$ is optimal for the method or that the extremal bodies are pentagons. The two constants differ by $\tfrac75-\tfrac{3}{\sqrt5}\approx0.05836$. We also say nothing about the chord conjecture.

\paragraph{Formal verification.} Theorem~\ref{thm:main} and the two strict inequalities at the start of Corollary~\ref{cor:compare} are formalized in Lean~4.37.1~\cite{Lean4} against Mathlib~\cite{Mathlib2020} (Section~\ref{sec:formal}). The Lean statement uses the Mathlib notions \code{EuclideanSpace}\,$\R$\,\code{(Fin 2)}, \code{Convex}, \code{IsCompact}, \code{interior}, \code{convexHull}, \code{Set.range} and \code{MeasureTheory.volume}. It is definitionally equal to the Formal Conjectures statement \code{Arxiv.\guillemotleft2610.08168\guillemotright.kuperberg\_quadrilateral} after replacing $3/\sqrt5$ by $7/5$. The public source and the revision used throughout are
\begin{center}
  \url{https://github.com/9mdlr975/kuperberg-quadrilateral-seven-fifths}\\
  commit \href{https://github.com/9mdlr975/kuperberg-quadrilateral-seven-fifths/commit/2dd9e5d69b4ce11a6c2397eaf30c5c4cacb659ab}{\texttt{2dd9e5d69b4ce11a6c2397eaf30c5c4cacb659ab}}.
\end{center}

\paragraph{Overview of the proof.} Section~\ref{sec:prelim} collects elementary facts on areas and on the trapezoid determined by a middle chord. Section~\ref{sec:frame} normalizes $K$ by a frame of maximal determinant, so that $K$ lies in the unit square $[0,1]^2$ and touches all four sides at the points
\[
  A=(0,a),\qquad B=(b,0),\qquad G=(1,a),\qquad D=(b,1),\qquad 0\le a,b\le\tfrac12 .
\]
Write $k=|K|\ge\frac12$. Section~\ref{sec:four} tests four candidates, namely the square (area $1$), the two axial middle-chord trapezoids (areas $T_x,T_y$), and a quadrilateral $\Qs$ bounded by the four frame sides translated to support lines. A hexagon inequality shows that failure of the first three forces $a,b>1/14$, and an exact identity gives $|\Qs|\le 2k^2$, so failure of all four forces $7/10<k<5/7$. Section~\ref{sec:midpoint} passes to the midpoint hull $\Kt=\conv(K\cup\{(0,\frac12),(\frac12,0),(1,\frac12),(\frac12,1)\})$. It bounds the area added by the midpoints, and forced contacts in the corners then give $|\Kt|<143/200$. Section~\ref{sec:caps} parametrizes the four corner caps of $\Kt$ by $40$ numbers in $[0,1]$ and expresses six middle-chord trapezoids exactly in terms of them. A signed-area inequality for two or three points of a cap, valid in every order, supplies the geometric constraints. Section~\ref{sec:cert} proves that these constraints are incompatible with all six trapezoids having area at least $97999/100000$. The proof is a single weighted sum of $621$ nonnegative terms, with no subdivision. Section~\ref{sec:assembly} assembles the argument.

\section{Preliminaries}
\label{sec:prelim}

We write $|S|$ for the Lebesgue measure of $S\subseteq\R^2$ and $\conv S$ for the convex hull. For points $P,Q,R$ put
\[
  \turn(P,Q,R)=(Q_x-P_x)(R_y-P_y)-(Q_y-P_y)(R_x-P_x),
\]
twice the signed area of the triangle $PQR$, positive for counterclockwise order. A real number $t$ is an \emph{enclosure value} of $K$ if there are $q_1,\dots,q_4$ with $K\subseteq\conv\{q_1,\dots,q_4\}$ and $|\conv\{q_1,\dots,q_4\}|=t$. Any enclosure value of a set $S\supseteq K$ is an enclosure value of $K$.

\begin{lemma}[Affine invariance]
\label{lem:affine}
Let $f$ be an affine map of $\R^2$ with linear part of determinant $\delta\ne0$. Then $|f(S)|=|\delta|\,|S|$ for every measurable $S$, and $t$ is an enclosure value of $f(K)$ if and only if $t/|\delta|$ is an enclosure value of $K$. In particular, if $f(K)$ has an enclosure value at most $\frac75|f(K)|$, then so does $K$.
\end{lemma}

\begin{proof}
The first statement is the change of variables formula for affine maps. Affine maps commute with convex hulls, so $f$ maps $\conv\{q_i\}$ onto $\conv\{f(q_i)\}$, and $f^{-1}$ is affine with determinant $1/\delta$.
\end{proof}

\begin{lemma}[Inscribed polygons]
\label{lem:inscribed}
Let $K$ be compact and convex. If $P,Q,R,S\in K$, then $\turn(P,Q,R)\le2|K|$ and $\turn(P,Q,R)+\turn(P,R,S)\le2|K|$. If $K$ is cut by a line $\ell$, then $|K|=|K\cap H^-|+|K\cap H^+|$ for the two closed half-planes $H^\pm$ bounded by $\ell$.
\end{lemma}

\begin{proof}
The triangle $PQR$ lies in $K$, and its area is $\frac12|\turn(P,Q,R)|$. For four points, the number
\[
  \tfrac12\bigl(\turn(P,Q,R)+\turn(P,R,S)\bigr)
\]
is the signed area of the closed polygon $PQRS$. If both turns are positive, then $Q$ and $S$ lie on opposite sides of $PR$, and the triangles $PQR$ and $PRS$ have disjoint interiors in $K$. Otherwise the sum is at most the larger single turn, and the triangle bound applies. The last statement holds because lines have measure zero.
\end{proof}

\paragraph{Middle-chord trapezoids.} Let $K$ be compact and convex with $|K|>0$, and let $n=(r,s)\ne0$. Choose an affine chart $\chi$ with linear part of determinant $\delta\neq0$ in which the second coordinate is the functional $\langle n,\cdot\rangle$. Let $h_0<h_1$ be the minimum and maximum of that coordinate on $\chi(K)$, which differ because $|K|>0$. Let $[\lambda,\rho]\times\{\frac{h_0+h_1}{2}\}$ be the section of $\chi(K)$ at the middle level. Put
\begin{equation}
\label{eq:Tmid}
  \Tmid(K,n)=\frac{(h_1-h_0)(\rho-\lambda)}{|\delta|}.
\end{equation}
Two such first coordinates differ by a nonzero scaling and an affine function of the level. The width and $|\delta|$ acquire the same factor, so the value is independent of the chart.

\begin{lemma}[Middle-chord trapezoid]
\label{lem:trap}
In the situation above, $\Tmid(K,n)$ is an enclosure value of $K$. If $K\subseteq S$ with $S$ compact and convex, then $\Tmid(K,n)\le\Tmid(S,n)$.
\end{lemma}

\begin{proof}
Work in the chart. The endpoint $(\lambda,\bar h)$, $\bar h=\frac{h_0+h_1}2$, is the leftmost point of $\chi(K)$ on the middle line. Every point of $\chi(K)$ above the middle line and every point below it are joined by a segment that crosses the middle line at abscissa at least $\lambda$. Hence every secant slope from $(\lambda,\bar h)$ to a lower point is at most every secant slope to an upper point, in the sense of $\mathrm d x/\mathrm d h$. A number between the supremum and the infimum gives a line through $(\lambda,\bar h)$, not parallel to the levels, that leaves $\chi(K)$ on its right. The same construction at $(\rho,\bar h)$ gives a line leaving $\chi(K)$ on its left. Intersected with the strip $h_0\le h\le h_1$, these two half-planes form a convex polygon $Z$ with at most four vertices that contains $\chi(K)$. It has bases on the two support lines and is a triangle if one base collapses. Each extreme level meets $\chi(K)$, so the two legs remain in order across the whole strip. The width of $Z$ at level $h$ is affine in $h$ and equals $\rho-\lambda$ at $\bar h$, so $|Z|=(h_1-h_0)(\rho-\lambda)$. Lemma~\ref{lem:affine} transfers this to $K$.

For monotonicity, let $Z'$ be the polygon built for $S$ over its strip $[h'_0,h'_1]\supseteq[h_0,h_1]$, with affine width $w'\ge0$. Since $Z'\supseteq\chi(K)$, we have $w'(\bar h)\ge\rho-\lambda$. Therefore
\[
  |Z'|=\int_{h'_0}^{h'_1}w'\ \ge\ \int_{h_0}^{h_1}w'=(h_1-h_0)\,w'(\bar h)\ \ge\ (h_1-h_0)(\rho-\lambda).\qedhere
\]
\end{proof}

\section{Normalization by a maximal frame}
\label{sec:frame}

\begin{lemma}[Maximal frame]
\label{lem:frame}
Let $K$ be a convex body. The function
\[
  \Phi(A,B,G,D)=\det(G-A,\,D-B)
\]
attains a positive maximum on $K^4$. If $(A,B,G,D)$ is a maximizer, the affine map
\[
  f(P)=\Bigl(\frac{\det(P-A,\,D-B)}{\Phi},\ \frac{\det(G-A,\,P-B)}{\Phi}\Bigr)
\]
has nonzero determinant and satisfies $f(K)\subseteq[0,1]^2$, $f(A)=(0,a)$, $f(G)=(1,a)$, $f(B)=(b,0)$ and $f(D)=(b,1)$ for some $a,b\in[0,1]$.
\end{lemma}

\begin{proof}
$\Phi$ is continuous on the compact set $K^4$. Its maximum is positive because a small ball around an interior point supplies two positively oriented independent differences. For $P\in K$, the maximality of $\Phi$ applied to the tuples $(P,B,G,D)$, $(A,B,P,D)$, $(A,P,G,D)$ and $(A,B,G,P)$, together with bilinearity, gives $0\le f(P)_x\le1$ and $0\le f(P)_y\le1$. The linear part sends $G-A,D-B$ to the standard basis, so its determinant is $1/\Phi$. Directly, $f(A)_x=0$, $f(G)_x=1$, $f(B)_y=0$ and $f(D)_y=1$. Moreover $f(G)_y-f(A)_y=\det(G-A,G-A)/\Phi=0$ and $f(D)_x-f(B)_x=0$.
\end{proof}

\begin{definition}
A \emph{frame} $(K;a,b)$ consists of a compact convex set $K\subseteq[0,1]^2$ and numbers $a,b$ such that $A=(0,a)$, $B=(b,0)$, $G=(1,a)$ and $D=(b,1)$ lie in $K$.
\end{definition}

The reflections $x\mapsto1-x$ and $y\mapsto1-y$ map a frame $(K;a,b)$ to frames $(\cdot\,;a,1-b)$ and $(\cdot\,;1-a,b)$, and the exchange of coordinates maps it to a frame $(\cdot\,;b,a)$. By Lemmas~\ref{lem:affine} and~\ref{lem:frame} it therefore suffices to prove:

\begin{theorem}[Normalized bound]
\label{thm:normalized}
Let $(K;a,b)$ be a frame with $a,b\le\frac12$ and put $k=|K|$. Then $K$ has an enclosure value at most $\frac75k$.
\end{theorem}

The turns of $ABG$ and $AGD$ are $a$ and $1-a$. Lemma~\ref{lem:inscribed} gives $k\ge\frac12$ even if two contacts coincide. In the formalization the Euclidean statement is transported to the coordinate space \mbox{\code{Fin 2 \(\to\)}~$\R$} by Mathlib's measure-preserving equivalence before Theorem~\ref{thm:normalized} is applied.

\begin{figure}[t]
\centering
\begin{subfigure}[b]{0.47\textwidth}
\centering
\begin{tikzpicture}[scale=5.0,line join=round]
  \fill[softfill] (0,0) rectangle (1,1);
  \fill[capfill] (0,0.3)--(0.12,0.11)--(0.4,0)--(0.5,0)--(0,0.5)--cycle;
  \fill[capfill] (0.5,0)--(0.77,0.08)--(1,0.3)--(1,0.5)--cycle;
  \fill[capfill] (1,0.5)--(0.91,0.67)--(0.67,0.92)--(0.5,1)--cycle;
  \fill[capfill] (0.5,1)--(0.4,1)--(0.15,0.81)--(0,0.5)--cycle;
  \fill[bodyfill,opacity=0.55] (0.4,0)--(0.77,0.08)--(1,0.3)--(0.91,0.67)--(0.67,0.92)--(0.4,1)--(0.15,0.81)--(0,0.3)--(0.12,0.11)--cycle;
  \draw[mutedslate,thin] (0,0) rectangle (1,1);
  \draw[mutedslate,densely dotted] (0.5,0)--(1,0.5)--(0.5,1)--(0,0.5)--cycle;
  \draw[accentbrick,dashed,thin] (0,0.3)--(0,0.5)--(0.15,0.81);
  \draw[accentbrick,dashed,thin] (0.4,0)--(0.5,0)--(0.77,0.08);
  \draw[accentbrick,dashed,thin] (1,0.3)--(1,0.5)--(0.91,0.67);
  \draw[accentbrick,dashed,thin] (0.4,1)--(0.5,1)--(0.67,0.92);
  \draw[accentcobalt,very thick] (0.4,0)--(0.77,0.08)--(1,0.3)--(0.91,0.67)--(0.67,0.92)--(0.4,1)--(0.15,0.81)--(0,0.3)--(0.12,0.11)--cycle;
  \draw[black,thin] (0,0.3)--(0.4,0)--(1,0.3)--(0.4,1)--cycle;
  \draw[black,thin,dash pattern=on 2pt off 1.5pt] (0,0.3)--(1,0.3) (0.4,0)--(0.4,1);
  \foreach \p in {(0,0.3),(0.4,0),(1,0.3),(0.4,1)} \fill \p circle (0.012);
  \foreach \p in {(0,0.5),(0.5,0),(1,0.5),(0.5,1)} \filldraw[fill=white,draw=black] \p circle (0.011);
  \node[left] at (0,0.3) {\small $A$};
  \node[below] at (0.4,0) {\small $B$};
  \node[right] at (1,0.3) {\small $G$};
  \node[above] at (0.4,1) {\small $D$};
  \node[left] at (0,0.5) {\scriptsize $M_L$};
  \node[below] at (0.5,0) {\scriptsize $M_B$};
  \node[right] at (1,0.5) {\scriptsize $M_R$};
  \node[above] at (0.5,1) {\scriptsize $M_T$};
  \node at (0.07,0.05) {\scriptsize $\Delta_0$};
  \node at (0.93,0.05) {\scriptsize $\Delta_1$};
  \node at (0.93,0.95) {\scriptsize $\Delta_2$};
  \node at (0.07,0.95) {\scriptsize $\Delta_3$};
  \node[accentcobalt] at (0.62,0.6) {\small $K$};
  \node[mutedslate] at (0.47,0.47) {\scriptsize $D_0$};
\end{tikzpicture}
\caption{Frame, midpoint hull and caps.}
\label{fig:frame}
\end{subfigure}\hfill
\begin{subfigure}[b]{0.5\textwidth}
\centering
\begin{tikzpicture}[scale=3.65,line join=round]
  \fill[softfill] (0,0) rectangle (1,1);
  \draw[mutedslate,thin] (0,0) rectangle (1,1);
  \fill[bodyfill,opacity=0.7] (0.4,0)--(0.77,0.08)--(1,0.3)--(0.91,0.67)--(0.67,0.92)--(0.4,1)--(0.15,0.81)--(0,0.3)--(0.12,0.11)--cycle;
  \draw[accentcobalt,very thick] (0.4,0)--(0.77,0.08)--(1,0.3)--(0.91,0.67)--(0.67,0.92)--(0.4,1)--(0.15,0.81)--(0,0.3)--(0.12,0.11)--cycle;
  \draw[accentbrick,thick] (0.404,-0.103)--(1.222,0.306)--(0.406,1.258)--(-0.139,0.3043)--cycle;
  \draw[black,thin,dash pattern=on 2pt off 1.5pt] (0,0.3)--(0.4,0)--(1,0.3)--(0.4,1)--cycle;
  \draw[accentcobalt,thick,dashed] (-0.0882,0)--(1.0730,0)--(0.8297,1)--(0.2059,1)--cycle;
  \draw[accentcobalt,thick] (0.0588,0.5)--(0.9514,0.5);
  \fill[accentcobalt] (0.0588,0.5) circle (0.014) (0.9514,0.5) circle (0.014);
  \node[accentbrick] at (1.17,0.82) {\small $\Qs$};
  \draw[accentbrick,thin] (1.082,0.77)--(0.977,0.592);
  \node[accentcobalt] at (0.62,-0.16) {\small trapezoid $T_x$};
  \node[accentcobalt,above] at (0.5,0.5) {\scriptsize middle chord};
  \node at (-0.06,0.322) {\scriptsize $A$};
  \node[above right] at (0.4,1) {\scriptsize $D$};
\end{tikzpicture}
\caption{Two enclosing quadrilaterals.}
\label{fig:quads}
\end{subfigure}
\caption{A normalized body $K$ (blue) with maximal frame $A,B,G,D$ ($a=\frac3{10}$, $b=\frac25$, frame determinant $1$). (a) The frame quadrilateral and its two unit diagonals; the side midpoints $M_L,M_B,M_R,M_T$ and the diamond $D_0$; the midpoint hull $\Kt$ adds the dashed pieces, and its four caps $\Kt\cap\Delta_i$ are shaded. (b) The side quadrilateral $\Qs$ bounded by the frame sides translated to support lines (Lemma~\ref{lem:side}), and the axial trapezoid of area $T_x$ whose legs support $K$ at the ends of the horizontal middle chord (Lemma~\ref{lem:trap}). For this body $|K|=0.70465$, $T_x\approx0.8925$ and $|\Qs|\approx0.9262$.}
\label{fig:one}
\end{figure}

\section{The first four candidates}
\label{sec:four}

Throughout this section $(K;a,b)$ is a frame with $a,b\le\frac12$ and $k=|K|$. The square $[0,1]^2$ contains $K$, so $1$ is an enclosure value. The functional $y$ ranges over $[0,1]$ on $K$ because $B,D\in K$. Hence the axial trapezoid of Lemma~\ref{lem:trap} for the normal $(0,1)$ has area $T_x=\rho-\lambda$, where $[\lambda,\rho]\times\{\frac12\}$ is the horizontal middle chord. Symmetrically, $T_y=\Tmid(K,(1,0))$ is the length of the vertical middle chord. Both are enclosure values.

\begin{lemma}[Hexagon bound]
\label{lem:hexagon}
$k\ge\frac14+\frac{(1-a)T_x}{2}$ and $k\ge\frac14+\frac{(1-b)T_y}{2}$.
\end{lemma}

\begin{proof}
Cut $K$ by the lines $y=a$ and $y=\frac12$, which is possible since $a\le\frac12$. Put $L=(\lambda,\frac12)$ and $R=(\rho,\frac12)$. The bottom piece contains the triangle $ABG$ of area $a/2$. The middle piece contains the trapezoid $AGRL$ with parallel sides $1$ and $T_x$ and height $\frac12-a$. The top piece contains the triangle $LRD$ of area $T_x/4$. By Lemma~\ref{lem:inscribed},
\[
  k\ \ge\ \frac a2+\frac{(1+T_x)(\frac12-a)}{2}+\frac{T_x}4\ =\ \frac14+\frac{(1-a)T_x}{2}.
\]
The second inequality follows by exchanging the coordinates.
\end{proof}

\begin{lemma}[Frame heights]
\label{lem:heights}
If $1>\frac75k$, $T_x>\frac75k$ and $T_y>\frac75k$, then $a>\frac1{14}$ and $b>\frac1{14}$.
\end{lemma}

\begin{proof}
First $k<\frac57$. By Lemma~\ref{lem:hexagon}, $\frac14\le k-\frac{(1-a)T_x}{2}<k\bigl(1-\frac{7(1-a)}{10}\bigr)$. If $a\le\frac1{14}$, the bracket is at most $1-\frac7{10}\cdot\frac{13}{14}=\frac7{20}$, and then $\frac14<\frac57\cdot\frac7{20}=\frac14$, a contradiction. Likewise $b>\frac1{14}$.
\end{proof}

\paragraph{The side quadrilateral.} Assume $0<a,b<1$. In the four corners of the square the frame sides $AB$, $BG$, $GD$ and $DA$ have the normal functionals $ax+by$, $a(1-x)+(1-b)y$, $(1-a)(1-x)+(1-b)(1-y)$ and $(1-a)x+b(1-y)$, which take the values $ab$, $a(1-b)$, $(1-a)(1-b)$ and $(1-a)b$ on the respective sides. Define the contact depths $c,d,e,f\in[0,1]$ by
\begin{align*}
  ab(1-c)&=\min_K\,(ax+by),\\
  a(1-b)(1-d)&=\min_K\,\bigl(a(1-x)+(1-b)y\bigr),\\
  (1-a)(1-b)(1-e)&=\min_K\,\bigl((1-a)(1-x)+(1-b)(1-y)\bigr),\\
  (1-a)b(1-f)&=\min_K\,\bigl((1-a)x+b(1-y)\bigr).
\end{align*}
The minima are attained, and they are at most the values on the frame sides because the frame points lie in $K$. They are nonnegative because $K\subseteq[0,1]^2$.

\begin{lemma}[Side quadrilateral]
\label{lem:side}
Let $0<a,b<1$ and put
\[
  O=\tfrac12\bigl(1+abc+a(1-b)d+(1-a)(1-b)e+(1-a)bf\bigr).
\]
Then $0\le O\le k$. The four lines through the contact points parallel to the frame sides bound the convex quadrilateral $\Qs$ with consecutive vertices
\begin{align*}
  P_A&=\bigl(-b(ac+(1-a)f),\ \ a+a(1-a)(f-c)\bigr),\\
  P_B&=\bigl(b+b(1-b)(d-c),\ \ -a(bc+(1-b)d)\bigr),\\
  P_G&=\bigl(1+(1-b)(ad+(1-a)e),\ \ a+a(1-a)(e-d)\bigr),\\
  P_D&=\bigl(b+b(1-b)(e-f),\ \ 1+(1-a)(bf+(1-b)e)\bigr).
\end{align*}
It contains $K$, and
\begin{equation}
\label{eq:side}
  |\Qs|=2O^2-\tfrac12\,a(1-a)\,b(1-b)\,(c-d+e-f)^2\ \le\ 2k^2.
\end{equation}
\end{lemma}

\begin{proof}
A minimizer of $ax+by$ lies in the closed corner triangle cut off by $AB$. Joining it to $A$ and $B$ gives a triangle of area $\frac12abc$ outside the frame quadrilateral. The same holds in the other three corners. These four triangles and $ABGD$ have disjoint interiors and lie in $K$, so $O\le k$ by Lemma~\ref{lem:inscribed}. Each displayed vertex lies on the two translated support lines through it, which is a direct substitution. Each edge vector of $\Qs$ is the corresponding frame edge vector multiplied by a positive factor, for example $(1-c)+(a+b)c+(1-b)d+(1-a)f>0$ for $P_AP_B$. Consecutive frame edges turn positively, with turns $a,1-b,1-a,b$. Hence the four inner half-planes intersect exactly in the convex quadrilateral $P_AP_BP_GP_D$, which contains $K$. The shoelace formula and a polynomial identity give the equality in~\eqref{eq:side}. Since $0\le O\le k$, we get $|\Qs|\le2O^2\le2k^2$.
\end{proof}

\begin{lemma}[Bad regime]
\label{lem:interval}
If $0<a,b<1$, $\frac75k<1$ and $\frac75k<|\Qs|$, then $\frac7{10}<k<\frac57$.
\end{lemma}

\begin{proof}
$\frac75k<|\Qs|\le2k^2$ gives $k>\frac7{10}$, and $\frac75k<1$ gives $k<\frac57$.
\end{proof}

\begin{remark}
Lemma~\ref{lem:side} also yields the inscribed octagon bound $O\le k$ used in earlier approaches. The certificate of Section~\ref{sec:cert} does not need it beyond Lemma~\ref{lem:interval}: only $k>\frac7{10}$ is used.
\end{remark}

\section{The midpoint hull and its area budget}
\label{sec:midpoint}

Let $M_L=(0,\frac12)$, $M_B=(\frac12,0)$, $M_R=(1,\frac12)$ and $M_T=(\frac12,1)$, and let $\Kt=\conv(K\cup\{M_L,M_B,M_R,M_T\})$ be the \emph{midpoint hull}. If $(K;a,b)$ is a frame then so is $(\Kt;a,b)$, and every enclosure value of $\Kt$ is one of $K$.

\begin{lemma}[Adding one midpoint]
\label{lem:addone}
Let $(K;a,b)$ be a frame with $a\le\frac12$ and $(l,\frac12)\in K$. Then $|\conv(K\cup\{M_L\})|\le|K|+\frac{(1-a)\,l}{2}$. Symmetrically, if $(r,\frac12)\in K$, then $|\conv(K\cup\{M_R\})|\le|K|+\frac{(1-a)(1-r)}{2}$.
\end{lemma}

\begin{proof}
If $M_L\in K$ there is nothing to prove. Otherwise $\conv(K\cup\{M_L\})$ is the union of the segments from $M_L$ to points of $K$. Put $P=(l,\frac12)$. Points of $K$ with $y\le\frac12$ lie in the quadrant at $M_L$ spanned by the directions of $M_LA$ (straight down) and $M_LP$ (to the right). A segment from $M_L$ to such a point either stays in the triangle $M_LAP$ or crosses the segment $AP\subseteq K$, after which it stays in $K$ by convexity. Points $p\in K$ with $p_y\ge\frac12$ have $p_x>0$: if $p_x=0$, then $M_L$ would lie on the segment $Ap\subseteq K$, since $a\le\frac12\le p_y$. By compactness some $Q\in K$ maximizes $(y-\frac12)/x$ on this upper part, and the same argument with the triangle $M_LPQ$ applies. The added area is therefore at most
\[
  |M_LAP|+|M_LPQ|=\frac{l(\frac12-a)}2+\frac{l(Q_y-\frac12)}{2}\le\frac{(1-a)l}{2}.
\]
The right-hand version follows by reflection.
\end{proof}

\begin{lemma}[Midpoint growth]
\label{lem:growth}
Let $(K;a,b)$ be a frame with $a,b\le\frac12$. Then
\[
  |\Kt|\le k+\frac{(1-a)(1-T_x)}{2}+\frac{(1-b)(1-T_y)}{2}.
\]
\end{lemma}

\begin{proof}
Add $M_L$ and then $M_R$, using the two endpoints $(\lambda,\frac12)$ and $(\rho,\frac12)$ of the horizontal middle chord of $K$. Both points still lie in the enlarged body, so Lemma~\ref{lem:addone} bounds the total cost by
\[
  \frac{(1-a)(\lambda+1-\rho)}2=\frac{(1-a)(1-T_x)}2.
\]
 The result $H$ is a frame with the same $a,b$. Adding $M_B$ and $M_T$ costs at most $(1-b)(1-T_y(H))/2$ by the transposed lemma. Since $T_y(K)\le T_y(H)$ by Lemma~\ref{lem:trap}, this is at most $(1-b)(1-T_y)/2$. Finally $\Kt$ equals the hull of $H$ with $M_B$ and $M_T$ adjoined.
\end{proof}

\paragraph{Caps.} Let $\Delta_0,\Delta_1,\Delta_2,\Delta_3$ be the corner triangles of the square with legs $\frac12$ at the corners $(0,0)$, $(1,0)$, $(1,1)$ and $(0,1)$, which we call BL, BR, TR and TL. Together with the diamond $D_0=\conv\{M_L,M_B,M_R,M_T\}$ of area $\frac12$ they partition the square up to null sets. For any compact convex $\Kt\subseteq[0,1]^2$ containing the four midpoints, define
\[
  u_i=8\,|\Kt\cap\Delta_i|\in[0,1],\qquad U=u_0+u_1+u_2+u_3 .
\]
Since $D_0\subseteq\Kt$,
\begin{equation}
\label{eq:U}
  U=8\bigl(|\Kt|-\tfrac12\bigr).
\end{equation}

\begin{lemma}[Forced contacts]
\label{lem:forced}
Let $(K;a,b)$ be a frame with $a,b\le\frac12$, and put $\alpha=1-2a$ and $\beta=1-2b$. Then $U\ge2(\alpha+\beta)-\alpha\beta$ for the midpoint hull $\Kt$.
\end{lemma}

\begin{proof}
In $\Delta_0$ the hull contains the quadrilateral $A\,B\,M_B\,M_L$ of area $\frac18-\frac{ab}2$, so $u_0\ge1-4ab=\alpha+\beta-\alpha\beta$. In $\Delta_1$ it contains the triangle $M_B\,G\,M_R$ of area $\frac14(\frac12-a)$, so $u_1\ge\alpha$. In $\Delta_3$ it contains $D\,M_L\,M_T$, so $u_3\ge\beta$. Finally $u_2\ge0$.
\end{proof}

\begin{proposition}[Area budget]
\label{prop:budget}
Let $(K;a,b)$ be a frame with $a,b\le\frac12$. Suppose that $\frac75k<1$, $\frac75k<T_x$, $\frac75k<T_y$ and $k>\frac7{10}$. Then
\[
  U<\tfrac{306}{175},\qquad a+b>\tfrac12,\qquad U<\tfrac{43}{25},\qquad |\Kt|<\tfrac{143}{200}.
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:heights}, $a,b>\frac1{14}$, and $k<\frac57$ gives $1-\frac75k>0$. Because $1-T_x<1-\frac75k$, $1-T_y<1-\frac75k$ and $1-a,1-b>0$,
\[
  \frac{(1-a)(1-T_x)}{2}+\frac{(1-b)(1-T_y)}{2}<\Bigl(1-\frac75k\Bigr)\Bigl(1-\frac{a+b}2\Bigr).
\]
With Lemma~\ref{lem:growth} and~\eqref{eq:U}, this gives $U<B(k,s)$, where $s=\frac{a+b}2$ and
\[
  B(k,s)=8\Bigl[k+\Bigl(1-\frac75k\Bigr)(1-s)-\frac12\Bigr].
\]
The function $B$ is decreasing in $s$. From $s>\frac1{14}$ we get $U<B(k,\frac1{14})=\frac{24}7-\frac{12}5k<\frac{24}7-\frac{42}{25}=\frac{306}{175}<\frac74$.

Write $S=\alpha+\beta\in[0,2]$ as in Lemma~\ref{lem:forced}. Then
\[
  4\Bigl(2S-\alpha\beta-\frac74\Bigr)=(S-1)(7-S)+(\alpha-\beta)^2 .
\]
If $S\ge1$, the right-hand side is nonnegative and Lemma~\ref{lem:forced} gives $U\ge\frac74$, a contradiction. Hence $S<1$, that is $a+b>\frac12$ and $s>\frac14$. Then $U<B(k,\frac14)=2-\frac25k<2-\frac7{25}=\frac{43}{25}$, and $|\Kt|=\frac12+\frac U8<\frac{143}{200}$.
\end{proof}

The forced contacts are the only place where the original orientation of the frame enters the residual argument. From now on only the following data are used.

\begin{definition}
A \emph{midpoint body} is a compact convex set $\Kt\subseteq[0,1]^2$ containing $M_L,M_B,M_R,M_T$.
\end{definition}

\begin{theorem}[Six trapezoids]
\label{thm:six}
Every midpoint body $\Kt$ with $|\Kt|\le\frac{143}{200}$, equivalently $U\le\frac{43}{25}$, has an enclosure value strictly less than $\theta=\frac{97999}{100000}$.
\end{theorem}

Sections~\ref{sec:caps} and~\ref{sec:cert} prove Theorem~\ref{thm:six}. Note that $\theta=\frac{49}{50}-\frac1{100000}$.

\section{Caps, contacts and six moving chords}
\label{sec:caps}

\paragraph{Cap coordinates.} For the corner $i$ let $\sigma_i$ be the symmetry of the square that moves corner $i$ to BL: the identity, $x\mapsto1-x$, the point reflection $(x,y)\mapsto(1-x,1-y)$, and $y\mapsto1-y$ for $i=0,1,2,3$. These symmetries permute the midpoints and preserve areas and enclosure values. In BL position use
\begin{equation}
\label{eq:tz}
  t=2x-2y,\qquad z=1-2x-2y .
\end{equation}
The map $(x,y)\mapsto(t,z)$ has determinant of absolute value $8$. It sends $\Delta_0$ to the triangle $\{0\le z\le1-|t|\}$, $M_L$ to $L=(-1,0)$ and $M_B$ to $R=(1,0)$. The cap $C_i=\sigma_i(\Kt)\cap\{z\ge0\}$ therefore becomes a compact convex set $\widehat C_i$ of area $u_i$ that contains the base $LR$ and lies in $\{0\le z\le1-|t|\}$; see Figure~\ref{fig:cap}.

\paragraph{Support depths.} For $(r,s)\in\{(1,1),(1,2),(2,1)\}$ and the corner $i$ put
\[
  \mathrm{depth}_i(r,s)=\max_{p\in\sigma_i(\Kt)}\bigl(1-2(r\,p_x+s\,p_y)\bigr).
\]
In cap coordinates the three scores are $z$, $\frac12(3z+t-1)$ and $\frac12(3z-t-1)$. On the square each score is at most $z$, and each score vanishes at $M_L$ or $M_B$. Hence every depth lies in $[0,1]$ and is attained at a point of the cap. We write
\[
  m_i=\mathrm{depth}_i(1,1),\qquad d_i=\mathrm{depth}_i(1,2),\qquad e_i=\mathrm{depth}_i(2,1).
\]
After applying one of the eight symmetries of the square to $\Kt$, we may assume
\begin{equation}
\label{eq:sorted}
  m_0\ge m_1,\qquad m_0\ge m_2,\qquad m_1\ge m_3 .
\end{equation}
Move a corner of greatest $m_i$ to BL, then exchange coordinates if necessary to put the larger of the two adjacent depths at BR. These operations permute the six directions used below and preserve $|\Kt|$ and all enclosure values. Ties are allowed.

\paragraph{Six points in each cap.} In each cap choose maximizers $M,G,H$ of the three scores. Let $m$, $g$ and $h$ be their heights, and put $J=\frac12(1+t_M)$. Then $g\ge d$ and $h\ge e$, because $d=\frac12(3g+t_G-1)\le g$ when $t_G\le1-g$, and similarly for $e$. Three further points $P,V,W$, with heights $p,v,w$, are endpoints of moving middle chords (Lemma~\ref{lem:moving}). All forty numbers
\[
  u_i,\ m_i,\ p_i,\ d_i,\ e_i,\ v_i,\ w_i,\ g_i,\ h_i,\ J_i\qquad(i=0,1,2,3)
\]
lie in $[0,1]$. Let $X(i)=i\oplus1$ and $Y(i)=i\oplus3$ (bitwise exclusive or). These are the corners adjacent to $i$ horizontally and vertically.

\begin{lemma}[Moving chords]
\label{lem:moving}
Let $(r,s)\in\{(1,1),(1,2),(2,1)\}$ and $j\in\{0,1\}$. Let $c=\mathrm{depth}_j(r,s)$ and $c'=\mathrm{depth}_{j+2}(r,s)$, computed in the local coordinates of the opposite corners $j$ and $j+2$. In the local frame of corner $j$, the functional $rx+sy$ ranges over $\bigl[\frac{1-c}2,\ r+s-\frac{1-c'}2\bigr]$. Its middle chord has one endpoint in each of the caps $X(j)$ and $Y(j)$. In the local coordinates~\eqref{eq:tz} of its own cap $i$, the endpoint satisfies
\begin{equation}
\label{eq:aligned}
  (r+s)\,t=(r-s)(1+z)+\mathrm{depth}_{X(i)}(r,s)-\mathrm{depth}_{Y(i)}(r,s).
\end{equation}
If the endpoints have heights $z,z'$, the middle-chord trapezoid of Lemma~\ref{lem:trap} has area
\begin{equation}
\label{eq:moving}
  \frac{\bigl(2(r+s-1)+c+c'\bigr)\,(2+z+z')}{4(r+s)} .
\end{equation}
\end{lemma}

\begin{proof}
The minimum of $rx+sy$ is $\frac12(1-c)$ by the definition of the depth. The maximum is read off at the opposite corner. The middle level is $\frac{r+s}2+\frac{c'-c}4$. In the $X(j)$ cap the coordinates in the frame of $j$ are $(1-(1-z+t)/4,(1-z-t)/4)$, and in $Y(j)$ they are $((1-z+t)/4,1-(1-z-t)/4)$. Substituting gives~\eqref{eq:aligned}, with the two depths interchanged between the caps. At $z=0$ the two solutions satisfy $|t|\le\frac23$, so the middle line crosses the two diamond edges of $D_0$ in the corners $X(j)$ and $Y(j)$ in their relative interiors. Moving outward along the line, the local height increases until the body ends, so each endpoint lies in the predicted cap, possibly on its base. For~\eqref{eq:moving}, the support height is $(r+s-1)+\frac{c+c'}2$. Adding the two instances of~\eqref{eq:aligned} shows that the horizontal separation of the endpoints is $s(2+z+z')/(2(r+s))$. The chart $(x,\,rx+sy)$ has determinant $s$, so~\eqref{eq:Tmid} gives the product divided by $s$.
\end{proof}

The three directions $(1,1)$, $(1,2)$ and $(2,1)$ with $j=0$, together with their reflections under $x\mapsto1-x$ for $j=1$, give six enclosing trapezoids. Applying~\eqref{eq:aligned} to the endpoints $P,V,W$ yields the encoded points of Table~\ref{tab:tags}, where a point is stored as $(z,\tau)$ with $\tau=6t$. The rows for $G,H,M$ restate the definitions. In each cap and for each tag,
\begin{equation}
\label{eq:pointineq}
  m-z\ge0,\quad 6(1-z)\pm\tau\ge0,\quad 6(1+2d-3z)-\tau\ge0,\quad 6(1+2e-3z)+\tau\ge0,
\end{equation}
since $m$ is the maximum height, $|t|\le1-z$ on the cap, and $d,e$ are maxima of the other two scores. Also $m\le u$, because the triangle $LMR$ has area $m$ in cap coordinates and lies in the cap.

\begin{table}[t]
\centering
\caption{The six encoded points of corner $i$, with $\tau=6t$; subscripts $X,Y$ refer to the corners $X(i),Y(i)$. Each trapezoid has area $\mathcal H\mathcal W/F$ for the pair $j\in\{0,1\}$ of supporting corners $j,j+2$.}
\label{tab:tags}
\small
\begin{tabular}{@{}ccc@{\qquad}cccc@{}}
\toprule
Tag & $z$ & $\tau$ & Family & $\mathcal H$ & $\mathcal W$ & $F$\\
\midrule
$P$ & $p$ & $3(m_X-m_Y)$ & $(1,1)$ & $2+m_j+m_{j+2}$ & $2+p_{X(j)}+p_{Y(j)}$ & $8$\\
$V$ & $v$ & $2(d_X-d_Y-1-v)$ & $(1,2)$ & $4+d_j+d_{j+2}$ & $2+v_{X(j)}+v_{Y(j)}$ & $12$\\
$W$ & $w$ & $2(1+w+e_X-e_Y)$ & $(2,1)$ & $4+e_j+e_{j+2}$ & $2+w_{X(j)}+w_{Y(j)}$ & $12$\\
$G$ & $g$ & $6(1+2d-3g)$ & & & & \\
$H$ & $h$ & $6(3h-1-2e)$ & & & & \\
$M$ & $m$ & $12J-6$ & & & & \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{A signed-area inequality valid in every contact order.} The decisive geometric input relates two or three points of one cap.

\begin{lemma}[Order-free cap inequality]
\label{lem:signed}
Let $\widehat C$ be a compact convex subset of $\{0\le z\le1-|t|\}$ of area $u$ containing $L=(-1,0)$ and $R=(1,0)$. For $n=2,3$ choose $P_1,\dots,P_n\in\widehat C$ in any order and with repetitions allowed, and encode them as $(z_j,\tau_j)$. Then
\begin{equation}
\label{eq:signed}
  6\bigl(2u-z_1-z_n\bigr)+\sum_{j=1}^{n-1}\bigl(\tau_j z_{j+1}-z_j\tau_{j+1}\bigr)\ \ge\ 0\qquad(n=2,3).
\end{equation}
\end{lemma}

\begin{proof}
Dividing by $12$ shows that~\eqref{eq:signed} states $\mathcal A\le u$, where $\mathcal A$ is the clockwise signed area of the closed path $L,P_1,\dots,P_n,R,L$. Fix $\mathcal H=\conv\{L,R,P_1,\dots,P_n\}\subseteq\widehat C$. The shoelace expression is affine in each $P_j$ separately. Replacing the points one at a time by a maximizing vertex of $\mathcal H$ does not decrease $\mathcal A$, so we may assume each $P_j$ is a vertex of $\mathcal H$. If $\mathcal H=LR$, all areas vanish. Otherwise the base $LR$ belongs to $\mathcal H$ and lies on its boundary, so the vertices of $\mathcal H$, listed from $L$ to $R$ along the upper boundary, have strictly increasing $t$. We call this the chain order. Since $\mathcal H$ is convex and $L$ is a vertex, the angular order around $L$ agrees with the chain order, and the same holds at $R$. Deleting the middle vertex $Y$ of three consecutive path vertices $X,Y,Z$ changes $\mathcal A$ by minus the clockwise area of $XYZ$.

For $n=1$ the path bounds the triangle $LP_1R\subseteq\mathcal H$. For $n=2$, if $LP_1P_2$ is not strictly clockwise, delete $P_1$. Otherwise $P_1$ precedes $P_2$ on the chain, and $L,P_1,P_2,R$ (omitting a repeated $R$) is a convex sub-polygon of $\mathcal H$. For $n=3$, delete $P_1$ if $LP_1P_2$ is not strictly clockwise, and delete $P_3$ if $P_2P_3R$ is not strictly clockwise. Otherwise $P_1,P_2,P_3$ occur in chain order and the path bounds a convex sub-polygon of $\mathcal H$. In every case $\mathcal A\le|\mathcal H|\le u$. Collinear and repeated points give zero triangle areas and fall under the deletion cases.
\end{proof}

\begin{figure}[t]
\centering
\begin{subfigure}[b]{0.47\textwidth}
\centering
\begin{tikzpicture}[scale=2.55,line join=round]
  \draw[mutedslate,densely dotted] (-1,0)--(0,1)--(1,0);
  \fill[capfill] (-1,0)--(-0.6,0.4)--(0.02,0.54)--(0.8,0.2)--(1,0)--cycle;
  \fill[accentbrick,opacity=0.18] (-1,0)--(-0.6,0.4)--(0.8,0.2)--(1,0)--cycle;
  \draw[accentbrick,thick] (-1,0)--(-0.6,0.4)--(0.02,0.54)--(0.8,0.2)--(1,0);
  \draw[accentcobalt,thick,-{Stealth[length=4pt]}] (-1,0)--(-0.8,0.2);
  \draw[accentcobalt,thick] (-0.8,0.2)--(-0.6,0.4);
  \draw[accentcobalt,thick,-{Stealth[length=4pt]}] (-0.6,0.4)--(0.1,0.3);
  \draw[accentcobalt,thick] (0.1,0.3)--(0.8,0.2)--(1,0);
  \draw[black,thick] (-1.12,0)--(1.12,0);
  \draw[mutedslate,dashed,thin] (-1.05,0.54)--(1.05,0.54);
  \node[mutedslate,right] at (1.05,0.54) {\scriptsize $z=m$};
  \fill (-1,0) circle (0.022) (1,0) circle (0.022);
  \fill[accentbrick] (0.02,0.54) circle (0.022) (-0.6,0.4) circle (0.022) (0.8,0.2) circle (0.022);
  \node[below] at (-1,0) {\small $L$};
  \node[below] at (1,0) {\small $R$};
  \node[above] at (0.02,0.56) {\scriptsize $M=G$};
  \node[left] at (-0.64,0.4) {\scriptsize $H=P_1$};
  \node[above right] at (0.8,0.2) {\scriptsize $P_2$};
  \node[mutedslate,right] at (0.28,0.8) {\scriptsize $z\le1-|t|$};
  \node at (0.05,0.13) {\scriptsize $\widehat C_0$};
  \draw[->,mutedslate] (-1.15,-0.18)--(1.2,-0.18) node[right] {\scriptsize $t$};
  \draw[->,mutedslate] (-1.15,-0.18)--(-1.15,1.0) node[above] {\scriptsize $z$};
\end{tikzpicture}
\caption{Cap coordinates of corner BL.}
\label{fig:capchart}
\end{subfigure}\hfill
\begin{subfigure}[b]{0.5\textwidth}
\centering
\begin{tikzpicture}[scale=3.4,line join=round]
  \fill[softfill] (0,0) rectangle (1,1);
  \draw[mutedslate,thin] (0,0) rectangle (1,1);
  \draw[mutedslate,densely dotted] (0.5,0)--(1,0.5)--(0.5,1)--(0,0.5)--cycle;
  \fill[bodyfill,opacity=0.7] (0,0.3)--(0.12,0.11)--(0.4,0)--(0.5,0)--(0.77,0.08)--(1,0.3)--(1,0.5)--(0.91,0.67)--(0.67,0.92)--(0.5,1)--(0.4,1)--(0.15,0.81)--(0,0.5)--cycle;
  \draw[accentcobalt,thick] (0,0.3)--(0.12,0.11)--(0.4,0)--(0.5,0)--(0.77,0.08)--(1,0.3)--(1,0.5)--(0.91,0.67)--(0.67,0.92)--(0.5,1)--(0.4,1)--(0.15,0.81)--(0,0.5)--cycle;
  \draw[accentbrick,thick] (-0.088,0.318)--(0.4531,-0.2231)--(1.1482,0.4418)--(0.3554,1.2346)--cycle;
  \draw[accentbrick,thin,dashed] (-0.05,0.96)--(0.96,-0.05);
  \draw[black,thin] (0.1337,0.7763)--(0.8007,0.1093);
  \fill[accentbrick] (0.1337,0.7763) circle (0.016) (0.8007,0.1093) circle (0.016);
  \fill (0.12,0.11) circle (0.014) (0.67,0.92) circle (0.014);
  \node[right] at (0.8007,0.1093) {\scriptsize $P_1$};
  \draw[mutedslate,thin] (0.1337,0.7763)--(-0.06,0.7763);
  \node[left] at (-0.06,0.7763) {\scriptsize $P_3$};
  \node[above right] at (0.11,0.1) {\scriptsize $M_0$};
  \node[above right] at (0.67,0.995) {\scriptsize $M_2$};
  \node[accentbrick,right] at (0.78,-0.12) {\scriptsize area $0.9071$};
\end{tikzpicture}
\caption{The moving chord for the normal $(1,1)$.}
\label{fig:moving}
\end{subfigure}
\caption{(a) The cap $\widehat C_0$ of the midpoint hull of Figure~\ref{fig:one} in the coordinates~\eqref{eq:tz}. Its area is $u_0=0.68$ and $m_0=0.54$. The maximizers of $z$ and of $\frac12(3z+t-1)$ coincide, as Lemma~\ref{lem:signed} permits. The blue path $L,P_1,P_2,R$ has clockwise area at most $u_0$. (b) The support lines $x+y=\frac{1-m_0}2$ and $x+y=2-\frac{1-m_2}2$ come from the corners BL and TR. The middle chord (black) ends in the caps BR and TL, and the trapezoid has area $\frac18(2+m_0+m_2)(2+p_1+p_3)\approx0.9071$.}
\label{fig:cap}
\end{figure}

\section{The subdivision-free certificate}
\label{sec:cert}

Collect the forty numbers of Section~\ref{sec:caps} in a vector $x=(x_1,\dots,x_{40})\in[0,1]^{40}$, ordered in ten blocks of four as $u,m,p,d,e,v,w,g,h,J$, and put $x_0=1$. A vector is \emph{feasible} if it satisfies the following conditions:
\begin{enumerate}
\item $x_0=1$ and $0\le x_i\le1$ for all $i$;
\item the sorting~\eqref{eq:sorted}, and $m_i\le u_i$, $d_i\le g_i$, $e_i\le h_i$ for every corner;
\item for every corner and every tag of Table~\ref{tab:tags}, the five point inequalities~\eqref{eq:pointineq};
\item the instances of~\eqref{eq:signed} for $8$ specified ordered pairs and $26$ specified ordered triples of tags, listed in Table~\ref{tab:rows}.
\end{enumerate}
For the vectors coming from a midpoint body these are consequences of Sections~\ref{sec:midpoint} and~\ref{sec:caps}, and $U=\sum_iu_i$. For $\nu\in\{(1,1),(1,2),(2,1)\}$ and $j\in\{0,1\}$ the six areas $\mathcal T_{\nu,j}=\mathcal H\mathcal W/F$ of Table~\ref{tab:tags} are quadratic polynomials in $x$.

\begin{table}[t]
\centering
\caption{The $34$ instances of Lemma~\ref{lem:signed} used by the certificate, by corner.}
\label{tab:rows}
\small
\begin{tabular}{@{}cll@{}}
\toprule
Corner & Pairs & Triples\\
\midrule
$0$ & $HW$, $MW$ & $PGW$, $PMW$, $VPW$, $VPG$, $VMW$, $HPW$, $HMW$, $MGW$\\
$1$ & $HW$, $HG$, $HM$ & $PGW$, $HPG$, $HGW$, $HMW$, $HMG$, $MPW$, $MPG$\\
$2$ & $HW$ & $VPW$, $VPG$, $VMW$, $HVG$, $HVM$, $HWG$, $HMW$, $MWG$\\
$3$ & $HW$, $HG$ & $HPW$, $HPG$, $HMG$\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Certificate]
\label{thm:cert}
If $x$ is feasible and $\sum_iu_i\le\frac{43}{25}$, then $\mathcal T_{\nu,j}(x)<\theta=\frac{97999}{100000}$ for at least one pair $(\nu,j)$.
\end{theorem}

\begin{proof}
Suppose all six trapezoid areas are at least $\theta$. With $D=100000$ and $N=97999\,F$, each family row gives the quadratic inequality $D\mathcal H\mathcal W-N\ge0$. For $\ell=n/100$, the identity
\[
  \mathcal H\bigl[\ell^2\mathcal W+\tfrac ND(\mathcal H-2\ell)\bigr]=\ell^2\bigl(\mathcal H\mathcal W-\tfrac ND\bigr)+\tfrac ND(\mathcal H-\ell)^2
\]
and $\mathcal H>0$ give the linear \emph{tangent inequalities}
\[
  D\,n^2\,\mathcal W+100\,N\,(100\,\mathcal H-2n)\ \ge\ 0,
\]
with $n\in\{257,282,307\}$ for the family $(1,1)$ and $n\in\{425,450,475\}$ for the families $(1,2)$ and $(2,1)$. Together with the constant $1$, the budget form $43-25U$, the sorting differences, the forms $u-m$, $1-u$, $d$, $e$, $v$, $w$, $p$, $g-d$, $h-e$ and the point inequalities~\eqref{eq:pointineq}, these give a list of affine forms that are nonnegative under the hypotheses.

The certificate is a sum
\begin{multline*}
  \Sigma(x)=\sum_{\text{$574$ terms}}c\,\ell_1(x)\ell_2(x)\ +\ \sum_{\text{$34$ terms}}c\,\mathcal S(x)\\
  +\ \sum_{\text{$5$ terms}}c\,\bigl(D\mathcal H\mathcal W-N\bigr)\ +\ \sum_{\text{$8$ terms}}c\,\Bigl(\sum_{i=0}^{40}\beta_ix_i\Bigr)^2
\end{multline*}
with positive integer weights $c$ and integer vectors $\beta$. The first sum runs over products of two of the nonnegative affine forms above, using all tangent rows except $n=425,450$ for $((1,2),0)$ and $n=425$ for $((2,1),0)$. The second sum runs over the $34$ signed-area rows $\mathcal S\ge0$ of Table~\ref{tab:rows}. The third uses the direct trapezoid rows of the families $(1,1)$ for $j=0,1$, $(1,2)$ for $j=1$ and $(2,1)$ for $j=0,1$. The family $(1,2)$ with $j=0$ enters only through its tangent rows. Each term is nonnegative, so $\Sigma(x)\ge0$, and there are $574+34+5+8=621$ terms.

The precise weighted list is \code{KuperbergQuadrilateral.Cert.Data.proofData} in \code{Certificate.lean} at the cited commit. Its blocks $0$ through $38$ give the terms in order. All weights and coefficients are integers. Expanding and collecting the coefficients of the monomials $x_ix_j$ with $i\le j$ gives
\[
  \Sigma(x)=-9883580636570322751296+\sum_{(i,j)\ne(0,0)}b_{ij}\,x_ix_j,\qquad
  \sum_{b_{ij}>0}b_{ij}=3650461101890240320736 .
\]
Every monomial lies in $[0,1]$, including the linear ones $x_0x_j$, so
\begin{align*}
  0\le\Sigma(x)&\le-9883580636570322751296+3650461101890240320736\\
  &=-6233119534680082430560<0,
\end{align*}
a contradiction.
\end{proof}

\begin{remark}[No subdivision]
The certificate covers the whole feasible region at once. There is no branch-and-bound, no case split on the parameters and no interval arithmetic. The only reduction is the sorting~\eqref{eq:sorted} by the symmetries of the square. The tangent inequalities are the only linearizations of the trapezoid condition. The budget enters both linearly and through products, and the octagon bound of Lemma~\ref{lem:side} is not used. All cap inequalities are local to a single corner. Combining all four corners in one degree-two certificate accounts for the coupling between each moving chord and its two supporting corners. The weights were proposed by a numerical search that combined linear programming with sparse squares suggested by small principal submatrices. The exact integer expansion verifies the result independently of that search. The original search output in JSON occupied $22{,}202$ bytes, with SHA-256 \tcode{87ab412c\dots cc1ada61}. The public proof uses the embedded Lean data.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:six}]
Sort $\Kt$ as in~\eqref{eq:sorted}. Choose the contacts of Section~\ref{sec:caps}, which gives a feasible vector, and note $U\le\frac{43}{25}$. Theorem~\ref{thm:cert} gives a trapezoid of area less than $\theta$ for the sorted body. It is an enclosure value of the sorted body and hence of $\Kt$.
\end{proof}

\section{Assembly}
\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:normalized}]
Let $(K;a,b)$ be a frame with $a,b\le\frac12$ and $k=|K|$. If $1\le\frac75k$, use the square. If $T_x\le\frac75k$ or $T_y\le\frac75k$, use an axial trapezoid. Otherwise Lemma~\ref{lem:heights} gives $\frac1{14}<a,b\le\frac12$, so Lemma~\ref{lem:side} applies. If $|\Qs|\le\frac75k$, use $\Qs$. Otherwise Lemma~\ref{lem:interval} gives $\frac7{10}<k<\frac57$, and Proposition~\ref{prop:budget} gives $|\Kt|<\frac{143}{200}$. By Theorem~\ref{thm:six}, $\Kt$, and hence $K$, has an enclosure value below
\[
  \tfrac{97999}{100000}=\tfrac{49}{50}-\tfrac1{100000}<\tfrac75\cdot\tfrac7{10}<\tfrac75k.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} and Corollary~\ref{cor:compare}]
Normalize by Lemma~\ref{lem:frame}, reflect so that $a,b\le\frac12$, apply Theorem~\ref{thm:normalized}, and pull the enclosure back with Lemma~\ref{lem:affine}. For the corollary, $\frac75=\frac{140}{100}$, and $\frac{141}{100}<\sqrt2$ gives $(1-26\cdot10^{-8})\sqrt2>(1-26\cdot10^{-8})\frac{141}{100}>\frac75$. Since $\sqrt2>141/100$, the ratio claim is equivalent to
\[
  10000(\sqrt2-7/5)>33700(\sqrt2-141/100)
  \quad\Longleftrightarrow\quad 23700\sqrt2<33517.
\]
Indeed, $33517^2-2\cdot23700^2=9289>0$.
\end{proof}

\begin{remark}[Strict margin and corroboration]
In the residual regime the conclusion holds with the margin $10^{-5}$. The general bound is non-strict. Separate tests on random and degenerate midpoint hulls, smooth-body approximations and $1{,}090$ end-to-end examples found no violation in $12{,}321{,}545$ rational checks. The largest recorded end-to-end ratio was approximately $1.3416407$, close to $3/\sqrt5$. For factors $\frac{1409}{1000}$ and $\frac{281}{200}$, the first budget estimate in Proposition~\ref{prop:budget}, recalculated for each factor, gave $U\le\frac{1691}{1000}$ and $U\le\frac{429}{250}$ respectively. The corresponding certificates have $545$ and $617$ terms. Both were checked separately and lie outside the formalization.
\end{remark}

\section{Formal verification}
\label{sec:formal}

\subsection{Statement and axioms}

In namespace \code{KuperbergQuadrilateral}, the theorem in \code{KuperbergQuadrilateral/Solution.lean} reads:
\begin{center}
\begin{minipage}{0.92\textwidth}
\small
\begin{alltt}
theorem kuperberg_quadrilateral_bound
    (K : Set (EuclideanSpace \(\mathbb{R}\) (Fin 2)))
    (hK : Convex \(\mathbb{R}\) K)
    (hc : IsCompact K)
    (hi : (interior K).Nonempty) :
    \(\exists\) q : Fin 4 \(\to\) EuclideanSpace \(\mathbb{R}\) (Fin 2),
      K \(\subseteq\) convexHull \(\mathbb{R}\) (Set.range q) \(\wedge\)
      volume (convexHull \(\mathbb{R}\) (Set.range q)) \(\le\) ENNReal.ofReal (7 / 5) * volume K
\end{alltt}
\end{minipage}
\end{center}
The binders and conclusion match, byte for byte, the frozen specification \code{Challenge.lean}, which ends in a single \code{sorry}. With \code{abbrev Plane := EuclideanSpace}\,$\R$\,\code{(Fin 2)} and $7/5$ in place of $3/\sqrt5$, the statement is definitionally equal (\code{Iff.rfl}) to the theorem
\[
  \text{\code{Arxiv.\guillemotleft2610.08168\guillemotright.kuperberg\_quadrilateral}}
\]
in the file \code{FormalConjectures/\allowbreak Arxiv/\allowbreak 2610.08168/\allowbreak KuperbergQuadrilateral.lean}~\cite{FormalConjectures2026}. The term \code{kuperberg\_quadrilateral\_bound} inhabits that type directly, and no custom definitions occur. Repeated points in \code{q : Fin 4 \(\to\) \dots} allow triangles. A segment cannot contain $K$ because $K$ has interior.

\newpage\noindent The \code{\#print axioms} checks give the following results.
\begin{itemize}
  \item \code{kuperberg\_quadrilateral\_bound}, \code{seven\_fifths\_lt\_141} and \code{seven\_fifths\_lt\_sqrt\_two} depend on \code{[propext, Classical.choice, Quot.sound]};
  \item the coefficient check \code{KuperbergQuadrilateral.Cert.Data.check}, proved by \code{decide +kernel}, depends on no axioms. It states
  \[
    \text{\footnotesize\ttfamily KuperbergQuadrilateral.Cert.Data.proofData.tree.bound true = -6233119534680082430560}.
  \]
\end{itemize}
A source scan of the $14$ library files found no occurrence of \code{sorry}, \code{admit}, \code{native\_decide}, a custom \code{axiom}, \code{unsafe}, \code{implemented\_by}, \code{extern}, \code{csimp}, \code{ofReduceBool}, \code{trustCompiler} or \code{maxHeartbeats~0}. All \code{set\_option} directives are finite heartbeat and recursion bounds in \code{Certificate.lean}.

\subsection{Module structure}

All $15$ Lean files begin with \code{module}. The $14$ library files contain $5{,}445$ lines, including comments and blanks. The separate \code{Challenge.lean} adds $28$ lines ($856$ bytes), for $5{,}473$ lines in total (Table~\ref{tab:modules}).

\begin{table}[!ht]
\centering
\caption{All $15$ modules at the pinned revision. The first $14$ form the proof library.}
\label{tab:modules}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lr>{\raggedright\arraybackslash}p{0.626\textwidth}@{}}
\toprule
File & Lines & Role\\
\midrule
\tcode{PolyArea.lean} & 512 & Proves determinant scaling, additivity across cuts, triangle and quadrilateral formulas, finite triangulation sums, and trapezoid area including collapsed bases.\\
\tcode{Normalization.lean} & 254 & Maximizes the determinant on four copies of the body, normalizes the frame, reflects the coordinates, and transports volume and enclosures to the Euclidean plane.\\
\tcode{Trapezoids.lean} & 278 & Constructs supporting lines for an arbitrary nonzero normal, computes middle-chord area, proves monotonicity, and derives both hexagon bounds.\\
\tcode{SideQuad.lean} & 346 & Inscribes the contact octagon, computes the four support intersections, and proves the exact area identity and the upper bound of twice the squared body area.\\
\tcode{MidpointGrowth.lean} & 266 & Bounds the area added by the four side midpoints, including the case of a segment that ends before the opposite edge of a covering triangle.\\
\tcode{CapAreas.lean} & 147 & Partitions the enlarged body, computes the absolute Jacobian of 8, and proves the lower bound from the frame contacts.\\
\tcode{CapSigns.lean} & 134 & Proves the signed two- and three-point area inequalities by cutting and interpolation, allowing any order and repeated contacts.\\
\tcode{CapSupports.lean} & 174 & Attains the three support depths in each cap and orders the corners by reflections and coordinate interchange.\\
\tcode{MovingChords.lean} & 191 & Locates the endpoints in the opposite pair of caps and computes the middle-chord areas in all six directions.\\
\tcode{Certificate.lean} & 2,726 & Defines \tcode{KuperbergQuadrilateral.Cert.WeightedSum} and checks the integer bound with \tcode{Cert.Data.check}. Uses eight active pair rows and 26 active triple rows.\\
\tcode{MidpointHull.lean} & 296 & Constructs the 40 scalar coordinates, proves feasibility, establishes the strict area budget, and obtains an enclosure below 97999/100000.\\
\tcode{Solution.lean} & 56 & Combines the candidates, proves the frozen statement, and establishes both strict numerical comparisons.\\
\tcode{Sanity.lean} & 61 & Verifies convexity, compactness, nonempty interior, and unit volume for the square. Applies the theorem and prints its dependencies.\\
\tcode{KuperbergQuadrilateral.lean} & 4 & Imports the solution and the unit-square check.\\
\tcode{Challenge.lean} & 28 & States the same theorem for the comparator, separately from the proof library.\\
\bottomrule
\end{tabular}
\end{table}

\newpage
The namespace \code{KuperbergQuadrilateral.Cert} contains \code{Feasible}, \code{Bad} and the area function \code{trap}. The inductive type \code{KuperbergQuadrilateral.Cert.WeightedSum} joins weighted leaves. Each leaf contains a \code{Row.linear}, \code{Row.geometric} or \code{Row.square} term. The theorem \code{Cert.impossible} combines \code{Cert.WeightedSum.nonneg} with \code{Cert.Tree.le\_bound} to rule out valid data when the computed upper bound is negative. Table~\ref{tab:xref} relates the geometry and the certificate to the declarations.

\begin{table}[!ht]
\centering
\caption{Lean declarations in namespace \tcode{KuperbergQuadrilateral}. The prefix \tcode{Cert.} identifies the certificate namespace.}
\label{tab:xref}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.2\textwidth}>{\raggedright\arraybackslash}p{0.53\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}@{}}
\toprule
Manuscript result & Lean declaration(s) & Module\\
\midrule
Theorem~\ref{thm:main} & \tcode{kuperberg\_quadrilateral\_bound} & \tcode{Solution}\\
Comparisons in Corollary~\ref{cor:compare} & \tcode{seven\_fifths\_lt\_141}, \tcode{seven\_fifths\_lt\_sqrt\_two} & \tcode{Solution}\\
Theorem~\ref{thm:normalized} & \tcode{normalized\_bound} & \tcode{Solution}\\
Lemma~\ref{lem:affine} & \tcode{area\_affine}, \tcode{Enclosed.pull}, \tcode{Bound.pull} & \tcode{PolyArea}, \tcode{Normalization}\\
Lemma~\ref{lem:inscribed} & \tcode{Body.tri}, \tcode{Body.four}, \tcode{Body.cut} & \tcode{PolyArea}\\
Lemma~\ref{lem:trap} & \tcode{Chord.enclose}, \tcode{Chord.mono}, \tcode{T\_mid\_mono} & \tcode{Trapezoids}\\
Lemma~\ref{lem:frame} & \tcode{maximal\_frame}, \tcode{normalized\_frame}, \tcode{reduce\_frame}, \tcode{reduce\_euclidean} & \tcode{Normalization}\\
Lemma~\ref{lem:hexagon} & \tcode{hexagon\_bound}, \tcode{hexagon\_bound\_y} & \tcode{Trapezoids}\\
Lemma~\ref{lem:heights} & \tcode{Frame.heights}, \tcode{Cert.frame\_height\_bound} & \tcode{MidpointHull}, \tcode{Certificate}\\
Lemma~\ref{lem:side} & \tcode{Frame.side\_enclosure}, \tcode{octagon\_bounds}, \tcode{Side.side\_identity} & \tcode{SideQuad}\\
Lemma~\ref{lem:interval} & \tcode{Cert.bad\_regime\_interval} & \tcode{Certificate}\\
Lemmas~\ref{lem:addone}, \ref{lem:growth} & \tcode{Frame.add\_left}, \tcode{Frame.add\_right}, \tcode{Frame.midpoint\_area} & \tcode{MidpointGrowth}\\
Identity~\eqref{eq:U} & \tcode{MidBody.total\_eq}, \tcode{MidBody.capArea\_le} & \tcode{CapAreas}\\
Lemma~\ref{lem:forced} & \tcode{Frame.forced} & \tcode{CapAreas}\\
Proposition~\ref{prop:budget} & \tcode{Frame.budget}, \tcode{Cert.refined\_total}, \tcode{Cert.forced\_sum}, \tcode{Cert.budget} & \tcode{MidpointHull}, \tcode{Certificate}\\
Depths, sorting~\eqref{eq:sorted} & \tcode{MidBody.support}, \tcode{MidBody.sort} & \tcode{CapSupports}\\
Lemma~\ref{lem:moving} & \tcode{MidBody.one\_direction}, \tcode{MidBody.moving} & \tcode{MovingChords}\\
Lemma~\ref{lem:signed} & \tcode{Base.two\_bound}, \tcode{Base.three\_bound}, \tcode{MidBody.pair\_row}, \tcode{MidBody.triple\_row} & \tcode{CapSigns}\\
Feasibility, Table~\ref{tab:tags} & \tcode{Contacts.feasible}, \tcode{Contacts.enclose}, \tcode{Cert.Feasible}, \tcode{Cert.pt} & \tcode{MidpointHull}, \tcode{Certificate}\\
Theorem~\ref{thm:cert} & \tcode{Cert.Data.check}, \tcode{Cert.Data.valid\_of\_geometry}, \tcode{Cert.Data.no\_bad\_data}, \tcode{Cert.Data.six\_small} & \tcode{Certificate}\\
Theorem~\ref{thm:six} & \tcode{MidBody.six\_small} & \tcode{MidpointHull}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Independent kernel verification}

Table~\ref{tab:kernel} reproduces the cold run recorded in \code{TRUST\_BOUNDARY.md} on 19~December 2026. The project build directory was absent. The run used cached dependencies, arm64 macOS, Lean~4.37.1 and Mathlib revision \code{58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf}. All nine dependency checkouts matched the manifest. The Lean, OpenMP and Rayon thread settings were two. Nanoda and the two verified comparisons used two workers each. Nanoda, \code{lean4lean}, \code{con-leche} and \code{con-ron} are independent implementations of Lean's type theory, while \code{leanchecker-paranoid} is a hardened build of Lean's own kernel.

\begin{table}[htbp]
\centering
\caption{Cold build and six-kernel verification. Each row is a separate process. The ordinary \tcode{leanchecker} replay uses Lean's kernel.}
\label{tab:kernel}
\scriptsize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lrr>{\raggedright\arraybackslash}p{0.37\textwidth}@{}}
\toprule
Check & Seconds & Exit & Evidence\\
\midrule
\tcode{lake --wfail build} & 16.668248000 & 0 & 5,379 jobs, 14 library modules, 0 warnings and 0 errors\\
\tcode{lake env leanchecker -v KuperbergQuadrilateral} & 20.848839375 & 0 & All 14 modules replayed\\
\tcode{lake build KuperbergQuadrilateral.Challenge} & 4.558025250 & 0 & 5,326 jobs, one warning for the intentional \tcode{sorry}\\
\tcode{leanexport} & 5.314527875 & 0 & Challenge closure\\
\tcode{leanexport} & 7.319508167 & 0 & Solution closure\\
\tcode{lake comparator} & 37.139673833 & 0 & Statement, axioms, Lean and Nanoda 0.4.31 accepted\\
\tcode{leanchecker-paranoid --from-export} & 23.910884042 & 0 & Solution accepted\\
\tcode{lean4lean --import} & 27.379003792 & 0 & 37,785 non-axiom declarations checked\\
\tcode{con-ron --verified --jobs=2 --compare} & 9.022522958 & 0 & Theorem justified\\
\tcode{con-leche --verified --jobs=2 --compare} & 13.031077875 & 0 & Theorem justified\\
\tcode{lake env lean --stdin} & 1.374704333 & 0 & Definitional equality, direct applications and axiom checks\\
\tcode{Lake.Manifest.load?} & 0.607654875 & 0 & Resolved \tcode{KuperbergQuadrilateral}\\
\bottomrule
\end{tabular}
\end{table}

\newpage
The local comparator used the separately generated exports without a process sandbox. It checked the statement and allowed axioms and ran Lean and Nanoda. The other four kernels checked the solution export or compared both exports. The successful \code{lean4lean} check used \code{--import}. A separate attempt to read compiled \code{.olean} files directly reported incompatible headers and exited with code~$1$.

\paragraph{Integrity.} The bundled \code{lean4export} 3.1.0 produced NDJSON format 3.1.0. The challenge has $3{,}011{,}921$ lines and $29{,}584$ declarations including four axioms. The solution has $4{,}448{,}994$ lines and $37{,}788$ declarations including three axioms. Only the challenge contains \code{sorryAx}. The source and export SHA-256 digests are
\begin{center}
\scriptsize
\begin{tabular}{@{}ll@{}}
\tcode{Challenge.lean} & \tcode{4b0945acda9ee3c6dfaf2fe874aed8682cfdc76ed0d475c1b24805ef5397230e}\\
\tcode{Solution.lean} & \tcode{d22ca260ecf7ae4bdabd0af6f75ecba82003b8a6f7a0fa7880b8935ae34ef6e1}\\
\tcode{Certificate.lean} & \tcode{f40884f17c7a8a2794c4ba2fe8083c3445334d9e55c70a4913a47fe20183dab8}\\
\tcode{challenge.ndjson} & \tcode{2995d11eb5ba5f034ee66fa2b65a79caabc625458e901385f444134145a1b7ef}\\
\tcode{solution.ndjson} & \tcode{652a6545cf10793ed259e8a16eda018e952f3cd86ca694f171449067677f9617}\\
\end{tabular}
\end{center}

\paragraph{Reproduction.} With the pinned toolchain, run the following commands. For the last command use an unprivileged Linux account with Bubblewrap. The exact export and replay commands appear in \code{BUILD\_VERIFICATION.md}.
\begin{center}
\small\ttfamily
\begin{tabular}{@{}l@{}}
lake exe cache get\\
lake --wfail build\\
lake env leanchecker -v KuperbergQuadrilateral\\
lake comparator --config=comparator.json --json
\end{tabular}
\end{center}

\clearpage
\section{AI assistance and compute disclosure}
\label{sec:disclosure}

The author directed and reviewed the work and takes responsibility for the manuscript. Table~\ref{tab:compute} records the AI assistance. The models ran on hosted services. Two Apple Silicon laptops handled the numerical search, exact certificate replay, stress tests, Lean builds and kernel checks. Verifying the proof requires no AI service.

\begin{table}[htbp]
\centering
\caption{Models and effort levels for the runs that contributed to the final result.}
\label{tab:compute}
\footnotesize
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}lll@{}}
\toprule
Stage & Model & Effort\\
\midrule
Earlier exploration and reductions (Sections~\ref{sec:frame}--\ref{sec:midpoint}) & \tcode{gemini-4-neon}, \tcode{claude-opus-5-5} & \tcode{xhigh}, \tcode{max}\\
Proof discovery and certificate search & \tcode{gpt-6.3-astra} & \tcode{max}\\
Independent mathematical audit and exact stress tests & \tcode{claude-opus-5-5} & \tcode{max}\\
Complete Lean~4.37.1 formalization & \tcode{gpt-6.3-astra} & \tcode{persistent}\\
Independent six-kernel release audit & \tcode{gemini-4-neon} & \tcode{xhigh}\\
Manuscript preparation & \tcode{claude-opus-5-5} & \tcode{high}\\
Manuscript review and independent replay & \tcode{gpt-6.3-astra} & \tcode{high}\\
\bottomrule
\end{tabular}
\end{table}

\end{document}